\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=153mm,textheight=234mm,centering,headsep=7mm]{geometry}
\usepackage[hidelinks,pdfauthor={},pdftitle={Arbitrary distortion of Tsirelson's space}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{T_\theta}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\mass}{\mu}
\title{Arbitrary distortion of Tsirelson's space}
\date{}

\begin{document}
\begin{abstract}
For each $0<\theta<1$ and each positive integer $r$ we construct an
equivalent norm on $T(\mathcal S_1,\theta)$ with infimum $\theta^r$ and
supremum $1$ on the original unit sphere of every infinite-dimensional
subspace. In particular, the Figiel--Johnson space $T$ is arbitrarily
distortable. The norm selects leaves of a norming tree by counting levels
from the leaf upwards, with a reset at a threshold determined by the
tree. Switching between two paths separates different counts. A shift
on limiting distributions shows that any prescribed count can carry
almost all the norm.
\end{abstract}
\maketitle

\section{Introduction}

How much can an equivalent norm oscillate on the unit sphere if we are
free to pass to an infinite-dimensional subspace? A Banach space is
\emph{arbitrarily distortable} if, for every $\lambda>1$, some equivalent
norm has ratio of supremum to infimum greater than $\lambda$ on the
original unit sphere of \emph{every} infinite-dimensional subspace.
The supremum of the achievable factors, with $1$ included, is the
\emph{distortion constant}.

Fix $0<\theta<1$. We write $\T=T(\mathcal S_1,\theta)$ for the completion
of $c_{00}$ over $\mathbb R$ or $\mathbb C$ in the norm
\begin{equation}\label{implicit}
 \norm{x}=\max\left\{\norm{x}_\infty,\
  \theta\sup_{k\le\min E_1,\ E_1<\cdots<E_k}
  \sum_{j=1}^k\norm{E_jx}\right\}.
\end{equation}
Here $E_jx$ denotes restriction to a nonempty finite interval of
$\N=\{1,2,\ldots\}$, and $E<F$ means $\max E<\min F$.
We write $T=T_{1/2}$ for the Figiel--Johnson space
\cite[\S2]{FJ}, dual to Tsirelson's original example \cite{Ts},
with the index shift discussed at the end. Write $S_Y=\{x\in Y:\norm{x}=1\}$.

\begin{theorem}\label{main}
For every $r\in\N$ there is an equivalent norm $q_r$ on $\T$ for which
the coordinate basis is $1$-unconditional and
\[
  \theta^r\norm{x}\le q_r(x)\le\norm{x}.
\]
For every infinite-dimensional subspace $Y$ of $\T$,
\[
   \inf_{x\in S_Y} q_r(x)=\theta^r,\qquad
   \sup_{x\in S_Y} q_r(x)=1.
\]
\end{theorem}

Thus the same sequence of norms witnesses arbitrary distortion on
every infinite-dimensional subspace. This answers Schlumprecht's
question about $T$ \cite[\S1]{Sch} and both questions in
Odell and Tomczak-Jaegermann \cite[Problem~4.1]{OT}.

Odell, Tomczak-Jaegermann and Wagner \cite[Proposition~2.7 and \S6]{OTW}
gave the lower bound $2$ for $T$ and observed the bound $1/\theta$ for
$\T$. On $T$, restricting terminal depths in norming trees to a fixed
residue class yields norms whose distortion is uniformly bounded on
further subspaces \cite[(1.7) and Theorem~2.1]{OT}. The criterion for
arbitrary distortion of mixed Tsirelson spaces in
\cite[Theorem~4.2(4)]{AO} does not cover geometric weights $\theta^n$.
For the dual space, Tcaciuc
\cite[Theorem~1.1]{Tc} recently proved that every infinite-dimensional
subspace of $\T^*$ has distortion constant $1/\theta$ in the real case.

We count levels on the way from each leaf to the root. Whenever the
incoming count is at least the smallest leaf label below the current
vertex, the count resets to zero. That same label bounds the number
of children. This allows us to shorten paths when two trees give very
different counts to the same leaf.

\section{Selecting leaves}

An \emph{ordinary tree} $F$ is finite, rooted and ordered. Its leaves have
distinct labels in $\N$, increasing from left to right. We identify a
leaf with its label. Write $I(v)$ for the leaves below a vertex $v$,
$m(v)=\min I(v)$ and $I(F)$ for the whole leaf set. Each internal
vertex $v$ has between $1$ and $m(v)$ children. Depth starts at zero
at the root. Put
\[
 F(x)=\sum_{i\in I(F)}w_F(i)|x_i|,\qquad
 w_F(i)=\theta^{d_F(i)},
\]
where $d_F(i)$ is the depth of $i$. A forest is a list of ordinary
trees with successive leaf sets. For $b\in\N$, let $V_b(x)$ be the supremum
of $\sum_{j=1}^a F_j(x)$ over forests of at most $b$ trees.

Restricting a tree to a subset of its leaves deletes empty branches
and keeps all surviving edges, even at vertices left with only one
child. This preserves depths and can only increase minima. For
$0\ne x\in c_{00}$ the supremum defining $V_b(x)$ is attained with
leaves in $\supp x$. Indeed, after restriction to the support one
may contract unary vertices for this maximization, leaving only
finitely many possibilities.

Splitting at the root and conversely joining trees on successive
intervals shows that $V_1$ satisfies \eqref{implicit}. This determines
the norm by induction on support size. If some $E_j$ contains $\supp x$,
the term after multiplication by $\theta$ is just $\theta\norm{x}$.
Otherwise all restrictions are proper. Hence $V_1(x)=\norm{x}$, and
joining a maximizing forest under one root gives
\begin{equation}\label{tail}
 \norm{x}\le V_b(x)\le\theta^{-1}\norm{x}
 \qquad(\min\supp x\ge b).
\end{equation}

Starting at leaf $i$ with count $0$, move up to the root. At each ancestor $v$ apply
\begin{equation}\label{rule}
 R_m(c)=
 \begin{cases}
 c+1 &\text{if } c<m,\\
 0 &\text{if } c\ge m,
 \end{cases}
 \qquad m=m(v).
\end{equation}
Call the second case a \emph{reset}. The final count $c_F(i)$ is the depth
of the last reset, or of $i$ if there was none. A fixed threshold $m$ would give depth modulo $m+1$.
The recursive sets in Moore \cite[\S2]{Mo} suggested the rule above. For $j\ge0$ put
\[
 \mass_j(F,x)=\sum_{\substack{i\in I(F)\\c_F(i)=j}}w_F(i)|x_i|,
 \qquad U_j(x)=\sup_F\mass_j(F,x).
\]
We take all ordinary trees $F$ and compute counts on the full tree.
Leaves outside $\supp x$ can affect \eqref{rule}. Since weights and
counts are independent of $x$, each $U_j$ is a seminorm bounded by
$\norm{\cdot}$. Set
\begin{equation}\label{q}
 q_r(x)=\max\{\theta^r\norm{x},U_r(x)\}.
\end{equation}
This norm extends to $\T$ with the asserted bounds and unconditionality.
We show that separated counts compete for mass and that each can
capture almost all the mass on suitable blocks.

\section{Comparing two counts}

\begin{proposition}\label{compare}
If $r,s\in\N$ and $s>2r$, then for $x\in c_{00}$,
\[
 U_r(x)+U_s(x)\le(1+\theta^r)V_6(x).
\]
\end{proposition}

Switching paths can double the branching bound and disrupt the order.
For related rearrangements see \cite[Propositions~3.2 and~3.4]{Ma} and
\cite[Lemma~4.7 and Proposition~4.8]{CS}.

\begin{lemma}\label{order}
Consider $a$ finite rooted trees with distinct labels in $\N$ across
all leaves. Allow arbitrary interlacing of the children's leaf sets and at
most $2m(v)$ children at each vertex $v$. There is an ordinary forest
of at most $3a$ trees with the same labels, each at its original depth.
\end{lemma}

\begin{proof}
We prove the stronger assertion that each output tree can be assigned to an input tree of
no larger minimum, with at most three assignments to each input.
Induct on the maximum height. For height zero just sort the leaves.

Set aside those input trees whose roots are leaves. Apply the
induction hypothesis to the collection of all child subtrees of the
remaining roots. Give each resulting tree a tag $p$, the minimum of
the \emph{parent} of the child to which it was assigned. Each tag is
at most its tree's minimum. Since the root of minimum $p$ has at
most $2p$ children, its tag occurs at most $3\cdot 2p=6p$ times.
Sort the tags, leaving the trees in place. The $j$th tag is
still at most the $j$th minimum, since the first $j$ trees already
carried $j$ tags at most that large.

For each run of equal tags $p$, take successive groups of sizes
$p,2p,3p$, stopping when the run ends and truncating the last group
if necessary. The first trees of these groups have minima at least
$p,2p,4p$, respectively, since minima increase strictly. Join each
group under one ordinary root and assign it to the input root of
minimum $p$. This restores exactly the level removed at the start.

Reinsert the singletons one at a time in order. If a singleton falls
inside the interval spanned by a tree, split that tree by restriction to the two
sides of the singleton, retaining unary edges. Keep the old assignment
on the left. Assign the singleton and the possible right part to the
singleton input. All the required bounds persist.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{compare}]
Take trees $F,G$ testing $U_r,U_s$ respectively. For each label $i$
selected by either test choose one path of length $D$ so that
\begin{equation}\label{cost}
 \text{sum of the selected weights at }i\ \le (1+\theta^r)\theta^D.
\end{equation}
If only one test selects $i$, keep its path. If both do and the depths
differ by at least $r$, keep the shorter path.

Suppose then that both select $i$ and $|d_F(i)-d_G(i)|<r$. On each
path list the depth of the leaf followed by the depths of the resets
in the order encountered going up. These lists decrease strictly and
end at $r$ and $s$. Read them in parallel until one list runs out or
two entries differ by more than $r$. This must happen since $s-r>r$.
The preceding entries exist and differ by at most $r$.

For this label, order the trees as $(P,Q)$ so that $Q$ has the
larger or the only next entry. Denote the preceding entries in that
order by $a,b$. Write the next entry of $Q$ as $h+r$ with $h\ge0$,
since all entries are at least $r$. The next entry of $P$ is absent
or strictly less than $h$. Since $a\ge b-r>h$, our paths have internal
vertices $v$ in $P$ at depth $h$ and $w$ in $Q$ at depth $h+r$.
There are no intervening resets after the entries $a,b$, so the counts
on arrival are $a-h-1$ and $b-(h+r)-1$. Since only $w$ resets,
\eqref{rule} gives
\begin{equation}\label{switch}
 m_P(v)>a-h-1\ \ge\ b-(h+r)-1\ \ge\ m_Q(w).
\end{equation}
Follow $P$ from its root to $v$, identify $v$ with $w$, and follow
$Q$ from $w$ to $i$. The resulting length is $D=d_Q(i)-r<d_P(i)$.
Thus the $Q$-weight is $\theta^r\theta^D$ and the $P$-weight is at
most $\theta^D$, proving \eqref{cost}.

Now group paths by their starting tree $P\in\{F,G\}$, writing $Q$
for the other tree. At a given $v$ in $P$ all paths switching there
use the \emph{same} $w$ in $Q$. Indeed, the interval spanned by $I(w)$
contains $m_P(v)$ by \eqref{switch} and $m_P(v)\le i$. The intervals
at depth $h+r$ in $Q$ are disjoint.

Keep the union of the initial segments in $P$, stopping each switching
path at its switch vertex. At each such $v$ attach a fresh copy of the
subtree at $w$, restricted to the labels switching at $v$, identifying
its root with $v$. No further switches occur in the copy. Thus $v$
has at most $m_P(v)+m_Q(w)\le 2m_P(v)$ children. Every label kept
below an original vertex was already below it in $P$, so minima
cannot decrease. Within the copies the degree bound holds by restriction.

This gives at most two trees with each selected label used once.
Apply Lemma~\ref{order}, sum \eqref{cost} against $|x_i|$ and take
independent suprema over $F,G$.
\end{proof}

\section{Concentrating the mass}

A \emph{block sequence} consists of nonzero finitely supported vectors
with successive supports. A \emph{block subspace} is the closed span of an infinite
block sequence.

\begin{proposition}\label{high}
For every block subspace $Z$ of $\T$ and every integer $j\ge0$, there
are finitely supported $x_n\in S_Z$ such that
\[
 U_j(x_n)\longrightarrow1,\qquad
 V_b(x_n)\longrightarrow1\quad\text{for each fixed }b\in\N.
\]
\end{proposition}

We shall use the following estimate twice. It is the averaging step
in Tcaciuc \cite[Lemma~5.3 and proof of Lemma~6.1]{Tc}.

\begin{lemma}\label{average}
Let $x_1,\ldots,x_k$ be successive blocks, $B_0=b<\min\supp x_1$ and
$B_i=\max\supp x_i$. Then
\[
 y=\frac{1}{k\theta}\sum_{i=1}^k x_i
 \quad\Longrightarrow\quad
 V_b(y)\le\left(1+\frac{b}{k\theta}\right)
              \max_{1\le i\le k}V_{B_{i-1}}(x_i).
\]
\end{lemma}

\begin{proof}
Denote the maximum by $C$. Take a maximizing forest for $V_b(y)$
on $\supp y$. At most $b$ blocks contain the minimum of a component
tree. On each of them the forest has value at most $V_b(x_i)\le C$.
Any other block met by the forest meets only one tree, starting in an
earlier block. Its root has at most $B_{i-1}$ children. These give
value at most $\theta V_{B_{i-1}}(x_i)\le\theta C$ after the root
factor is included. Summing and dividing by $k\theta$ proves the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{high}]
For a pair $(F,x)$ with $F(x)=1$, the masses
$\mass(F,x)=(\mass_j(F,x))_{j\ge0}$ form a probability distribution.
Let $K$ consist of all coordinatewise limits of such distributions
along sequences $(F_n,x_n)$ with $x_n\in Z\cap c_{00}$,
\begin{equation}\label{limits}
 \min(I(F_n)\cup\supp x_n)\longrightarrow\infty,\qquad
 V_b(x_n)\longrightarrow1\quad\text{for every fixed }b.
\end{equation}
In particular $1\le\norm{x_n}\to1$. Each $p\in K$ has
$\sum_{j\ge0}p_j\le1$. The set $K$ is closed under coordinatewise
limits by diagonal selection. Indeed, for the $n$th distribution
in a convergent sequence in $K$, take a witnessing pair beyond $n$
with $V_n(x)\le 1+1/n$ and error at most $1/n$ on the first $n$
coordinates. Use $1\le V_b(x)\le V_n(x)$ for $b\le n$.

\smallskip
\noindent\emph{The set $K$ is nonempty.}
Put
\[
 A_b=\inf\{V_b(x):x\in S_Z\cap c_{00},\ \min\supp x>b\},
 \qquad A=\sup_b A_b.
\]
By \eqref{tail}, $1\le A_b\le A\le\theta^{-1}$. We show that
$A^2\le A$. Fix $b,k\in\N$ and choose successive unit blocks
$x_1,\ldots,x_k$ in $Z$ beyond $bk$ with
$V_{B_{i-1}}(x_i)\le A+1/k$, using the notation of Lemma~\ref{average}.
At step $i$ put $d=\max\{bk,B_{i-1}\}$. Choose $x_i$ supported
beyond $d$ with $V_d(x_i)\le A_d+1/k$ and use $V_{B_{i-1}}\le V_d$.

For the average $y$ of Lemma~\ref{average}, join the forests norming
$V_b(x_i)$ on their respective supports under one root. They have
at most $bk$ trees in total, so $\norm{y}\ge k^{-1}\sum_i V_b(x_i)
\ge A_b$. Since $y$ itself is supported beyond $b$,
\[
 A_b^2\le A_b\norm{y}\le V_b(y)
       \le\left(1+\frac{b}{k\theta}\right)(A+1/k).
\]
Let $k\to\infty$ and take the supremum over $b$. Thus $A^2\le A$
and every $A_b=1$. Take $x_n\in S_Z\cap c_{00}$ beyond $n$ with
$V_n(x_n)\le1+1/n$ and a norming tree $F_n$ on its support.
The pairs satisfy \eqref{limits}, and their distributions have a
coordinatewise convergent subsequence.

\smallskip
\noindent\emph{A shift preserves $K$.}
We claim that
\begin{equation}\label{map}
 p\in K\quad\Longrightarrow\quad
 Sp=\left(1-\sum_{j\ge0}p_j,\ p_0,p_1,\ldots\right)\in K.
\end{equation}
The first coordinate recovers exactly the mass lost in taking the
coordinatewise limit.

Fix $n\ge2$ and set $k=n^2$, $M=k+1$. From a sequence witnessing
$p$, choose $k$ pairs $(F_i,x_i)$ with $I(F_i)\cup\supp x_i$
successive and beyond $M$. Put $B_0=n$ and
$B_i=\max\supp x_i$. Require
\[
 V_{B_{i-1}}(x_i)\le1+1/n,\qquad
 \sum_{j=0}^{M-1}|\mass_j(F_i,x_i)-p_j|\le1/n.
\]
Both conditions hold eventually at step $i$ because $M$ and
$B_{i-1}$ are then fixed.

Put $y=(k\theta)^{-1}\sum_i x_i$. Form $H$ by giving a new root
the leaf $M$ as first child, followed by $F_1,\ldots,F_k$.
Thus $H$ has $M$ children at its root and minimum $M$. The extra leaf sets
the threshold in \eqref{rule} and contributes zero since $y_M=0$. In particular
\[
 1=H(y)\le V_n(y)\le
 \left(1+\frac1{n\theta}\right)(1+1/n).
\]
The root factor $\theta$ cancels the factor $\theta^{-1}$ in $y$.
Writing $\bar\mass=k^{-1}\sum_{i=1}^k\mass(F_i,x_i)$, we get exactly
\[
 \mass(H,y)=\left(1-\sum_{j=0}^{M-1}\bar\mass_j,\
                       \bar\mass_0,\ldots,\bar\mass_{M-1},0,\ldots\right).
\]
For $j\ge1$ we have $\mass_j(H,y)\to p_{j-1}$. Also
\[
 \big|\mass_0(H,y)-(Sp)_0\big|\le 1/n+\sum_{j\ge M}p_j\longrightarrow0.
\]
This proves \eqref{map}.

\smallskip
\noindent\emph{Every point mass belongs to $K$.}
Take any $p\in K$. The entries of $Sp$ sum to one, so each further
application of $S$ simply shifts the distribution one place to the right.
Thus $S^n p\to0$ coordinatewise and $0\in K$ by closedness. Now
$S0=e_0$ and $S^{j+1}0=e_j$ for every $j\ge0$.
For a sequence witnessing $e_j$, the outer terms in
$\mass_j(F_n,x_n)\le U_j(x_n)\le\norm{x_n}$ both tend to one.
Normalizing $x_n$ proves the assertion.
\end{proof}

\section{Proof of the theorem}

\begin{proof}[Proof of Theorem~\ref{main}]
First take an arbitrary block subspace $Z$. Proposition~\ref{high}
with $j=r$ gives $\sup_{S_Z} q_r=1$. Apply it again with $j=2r+1$.
For the resulting unit vectors Proposition~\ref{compare} gives
\[
 \limsup_n U_r(x_n)
 \le\lim_n\big((1+\theta^r)V_6(x_n)-U_{2r+1}(x_n)\big)=\theta^r.
\]
It follows from \eqref{q} that $q_r(x_n)\to\theta^r$.

Finally let $Y$ be any infinite-dimensional subspace and fix
$0<\delta<1$. Choose a normalized block sequence $(z_i)$ and
$y_i\in S_Y$ with $\sum_i\norm{z_i-y_i}<\delta$. At each step the subspace of $Y$ vanishing through the preceding block
has finite codimension. Take $y_i$ there, then truncate and normalize
to obtain $z_i$. If $z=\sum a_i z_i$ is a finite linear combination
of norm one, contractivity of coordinate projections gives $|a_i|\le1$.
Thus $\sum a_i y_i$ is within $\delta$ of $z$, and its normalization
is within $2\delta$. Since $q_r$ is $1$-Lipschitz for $\norm{\cdot}$,
both endpoints pass to $S_Y$ on letting $\delta\downarrow0$.
\end{proof}

\medskip
\noindent\emph{Indexing convention.}
The conclusions also hold with the strict inequality
$k<\min E_1$ used in \cite[\S2]{FJ}.
On the tail from coordinate $2$ onwards, subtracting one from each
index identifies this strict convention isometrically with the one
used here. Extend the transported norm from the tail by taking the
maximum of its value on the tail projection and $\theta^r$ times
the original strict norm. Every infinite-dimensional subspace has
infinite-dimensional intersection with the tail.

\section*{Use of artificial intelligence and acknowledgments}
OpenAI Codex (GPT-6) developed the construction and proofs, searched
the literature and prepared the manuscript. Additional instances of the
model looked for counterexamples and proposed simplifications. Finite
computations tested the tree arguments during development. The proof
is independent of those computations. Codex was further used to produce a Lean formalisation
which is distributed with this Hexagon publication.
The human author would like to pay a particular acknowledgment to \cite{Tc} for it's clear exposition
and guidance towards this problem.

\end{document}